\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp stability of the Robin torsion maximum},
 pdfauthor={Yiheng Fang}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\newcommand{\Leb}{\mathcal L^n}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diag}{diag}

\title{Sharp stability of the Robin torsion maximum}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a bounded Lipschitz domain of unit ball volume in dimension
$n\ge2$, we bound the deficit in the maximum of the Robin torsion
function from below by the square of the Fraenkel asymmetry times
a dimensional constant. The bound is uniform for Robin parameters
$\beta\ge1$ and sharp on volume-preserving ellipsoids. A supremal
convolution reduces the problem to Dirichlet torsional stability on
an auxiliary open set. We transfer the resulting estimate to the
original domain by controlling the full variation of the inverse
contact map minus the identity. The measure in the subsolution
inequality controls the singular part of this derivative.
\end{abstract}



\section{Introduction}

How close is a domain to a ball if the maximum of its Robin torsion
function is nearly optimal? We give a sharp estimate that remains
uniform as the Robin parameter tends to infinity.

Write $B_r(a)=\{x\in\R^n:|x-a|<r\}$, $B_r=B_r(0)$ and $\omega=|B_1|$.
For $0<|L|<\infty$ define the Fraenkel asymmetry by
\[
 \A(L)=\inf_{a\in\R^n}\frac{|L\triangle B_{r_L}(a)|}{|L|},
 \qquad r_L=(|L|/\omega)^{1/n},
\]
where $\triangle$ denotes symmetric difference. On a bounded Lipschitz
domain $\Omega$ the Robin torsion function $u=u_{\Omega,\beta}$ is the
unique weak solution of $-\Delta u=1$, $\partial_\nu u+\beta u=0$.
Thus for all $\phi\in H^1(\Omega)$,
\begin{equation}\label{weak}
 \int_\Omega\nabla u\cdot\nabla\phi\,dx+
 \beta\int_{\partial\Omega}u\phi\,d\mathcal H^{n-1}=\int_\Omega\phi\,dx,
\end{equation}
with Sobolev traces and outer normal $\nu$. Put
\[
 q=\frac1{2n},\qquad b=\frac1{n\beta},\qquad Q(z)=q(1-|z|^2).
\]
On $B_1$ the solution is $v=b+Q$, with maximum $b+q$.

\begin{theorem}\label{main}
For every $n\ge2$ there is $c_n>0$ such that if $\Omega\subset\R^n$
is a bounded Lipschitz domain with $|\Omega|=\omega$ and
$1\le\beta<\infty$, then
\begin{equation}\label{bound}
 \delta(\Omega,\beta):=\frac1{2n}+\frac1{n\beta}
 -\|u_{\Omega,\beta}\|_{L^\infty(\Omega)}\ge c_n\A(\Omega)^2.
\end{equation}
For $\Omega_s=\diag(e^s,e^{-s},1,\ldots,1)B_1$ and $|s|\le1/4$,
\[
 \A(\Omega_s)\asymp_n |s|,\qquad
 \delta(\Omega_s,\beta)\asymp_n s^2
\]
uniformly for $\beta\ge1$. Thus the exponent is optimal even for
each fixed $\beta$ in this range.
\end{theorem}

Here $\asymp_n$ denotes two-sided bounds by positive dimensional
factors. For $R=r_\Omega$, scaling $u$ to $R^{-2}u(R\,\cdot)$ replaces
$\beta$ by $R\beta$. Hence if $R\beta\ge1$, the deficit relative to
$B_R$ is at least $c_nR^2\A(\Omega)^2$.

\subsection{Comparison results}
Let $u^\sharp$ be the Schwarz rearrangement on $B_1$. For $\beta>0$,
the comparison $u^\sharp\le v$ holds in the plane by Alvino, Nitsch
and Trombetti \cite{ANT}. Tang and Wang \cite[Theorem~1.1]{TW} proved
it for $n\ge2$, and Li, Wang and Yang \cite[Theorem~1.1]{LWY}
independently for $n\ge3$. Equimeasurability gives
\[
 0\le\delta=\|v\|_\infty-\|u^\sharp\|_\infty
 \le\|v-u^\sharp\|_\infty.
\]
Amato, Barbato, Cito, Masiello and Paoli \cite[Theorem~1.4]{ABCMP}
bound the last norm below by $c\A(\Omega)^3$ uniformly in $\beta$ in
the plane. This leaves open a lower bound for the difference of peaks.

For integral Robin torsion, Bucur, Giacomini and Nahon \cite{BGN}
proved quantitative Saint-Venant stability. The quadratic Lorentz
comparisons in \cite[Theorems~1.2 and~1.3]{ABCMP} have constants
tending to zero as $\beta\to\infty$. In fact, for $n=2$ and $k=1$,
\cite[Theorem~1.2]{ABCMP} gives a quadratic peak estimate at fixed
$\beta$. For nonnegative $f\in L^2(\Omega)$ the constant in that
theorem depends on $f$ only through $\|f\|_1$. Normalize this norm
to one. Since $L^{1,1}=L^1$,
symmetry of the form in \eqref{weak} converts the comparison of the
integrals of the solutions with data $f$ and $f^\sharp$ into
\[
 c(\beta)\A(\Omega)^2\le\int_{B_1}v f^\sharp-\int_\Omega u f
 \le b+q-\int_\Omega u f.
\]
Take $f$ to be the normalized indicator of
$\{u>\|u\|_\infty-\eta\}$. Then $c(\beta)$ stays fixed as
$\eta\downarrow0$ and $\int_\Omega u f\to\|u\|_\infty$. The restriction
$k\le n/(2n-2)$ excludes this argument for $n>2$. For Dirichlet data,
Acampora, Lamboley and Mazari-Fouquer \cite{ALM} obtained sharp
Talenti stability up to the supremum norm.

\subsection{Strategy}
The supremal convolution $U$ of Tang and Wang \cite[Sections~2--3]{TW}
has positivity set $D$ of volume at most $\omega$. Its maximum
determines $\delta$. We show that for small $\delta$ the Dirichlet
torsional rigidity of $D$ is within $C\delta$ of that of $B_1$.
Sharp Dirichlet stability then places $D$ within $C\sqrt\delta$ in
measure of a ball.

The difficulty is to recover $\Omega$ from $D$. Almost every $y\in D$
has a unique contact point $S(y)\in\Omega$. The volume loss controls
the absolutely continuous part of $D(S-\Id)$, but the maximizer may
jump. Proposition~\ref{inverse} and Lemma~\ref{profile} use the measure
$\Leb+\Delta U$ to control the singular part as well. For small
positive $\delta$, on a single large
superlevel set we obtain bounds of order $\sqrt\delta$ for both the
total variation and the perimeter excess. Together they control the
volume that $S$ sends outside a translated ball, even for disconnected
superlevel sets.

\section{Interior contacts and volume}

Below $c,C$ depend only on $n$ unless indicated otherwise. We use
Euclidean and Frobenius norms, write $\Leb$ for Lebesgue measure and
$f_+=\max(f,0)$, and use the area and coarea formulas as in \cite{EG}.

The trace theorem and the Poincar\'e inequality with boundary term
give existence and uniqueness in $H^1(\Omega)$ by Lax--Milgram.
Testing with $\min(u,0)$ gives $u\ge0$. Since $u+q|x|^2$ is harmonic,
we use the smooth interior representative. If $\Omega\subset B_R$,
then $\Phi=q(R^2-|x|^2)+Rb$ satisfies $-\Delta\Phi=1$ and
$\partial_\nu\Phi+\beta\Phi\ge(R-x\cdot\nu)/n\ge0$ almost everywhere
on $\partial\Omega$. Testing the difference with $(u-\Phi)_+$ gives
$u\le\Phi$, so $\sup_\Omega u=\|u\|_\infty<\infty$.

\begin{lemma}\label{barrier}
If a polynomial $p$ majorizes $u$ in $\Omega$ and
$g=\partial_\nu p+\beta p\ge\gamma>0$ almost everywhere on
$\partial\Omega$, then $\liminf_{\Omega\ni x\to x_0}(p-u)(x)>0$
at every $x_0\in\partial\Omega$.
\end{lemma}

\begin{proof}
The exterior cone at $x_0$ gives, for all small $\rho>0$, a point
$a$ with $|a-x_0|=\rho$ and $\dist(a,\Omega)\ge\kappa\rho$ for some
fixed $\kappa>0$. Put
\[
 \psi=A\rho^2\big[(\rho/|x-a|)^n-(2/3)^n\big].
\]
On $\Omega\cap\{\psi>0\}$ we have
$\Delta\psi=2nA(\rho/|x-a|)^{n+2}\ge1+\Delta p$ for $A$ large
independently of $\rho$. Since $|\psi|+\rho|\nabla\psi|
\le C_{A,\kappa,n}\rho^2$ on $\overline\Omega$, we can then take
$\rho$ small for fixed $\beta$ so that
$\partial_\nu\psi+\beta\psi\le\gamma$. With $\phi=(\psi-p+u)_+$,
which vanishes where $\psi\le0$, integration by parts gives
\begin{align*}
 \int_\Omega|\nabla\phi|^2+\beta\int_{\partial\Omega}\phi^2
 &=\int_\Omega(1+\Delta p-\Delta\psi)\phi\\
 &\quad+\int_{\partial\Omega}(\partial_\nu\psi+\beta\psi-g)\phi\le0.
\end{align*}
Thus $p-u\ge\psi$ in $\Omega$ and $\psi(x_0)>0$.
\end{proof}

Set $\theta=\beta/(1+\beta)$, $z_y(x)=(y-\theta x)/(1-\theta)$ and
\begin{equation}\label{conv}
 U(y)=\sup_{x\in\Omega}\{\theta(u(x)-b)+(1-\theta)Q(z_y(x))\},
 \qquad D=\{U>0\}.
\end{equation}
The quadratics have locally uniformly bounded gradients in $y$, so
$U$ is locally Lipschitz. Boundedness of $u$ and $\Omega$ implies
$U(y)\to-\infty$ at infinity. Varying $x$ and $z_y(x)$ freely gives
\begin{equation}\label{peak}
 M:=\max_{\R^n}U=\theta(\|u\|_\infty-b)+(1-\theta)q=q-\theta\delta.
\end{equation}

\begin{lemma}\label{contact}
For $y\in D$ the supremum is attained in $\Omega$. If $y_j\to y\in D$
and $x_j$ maximizes at $y_j$, every cluster point of $(x_j)$ lies in
$\Omega$ and maximizes at $y$.
\end{lemma}

\begin{proof}
By \eqref{conv}, $p_y(x)=U(y)/\theta+(1+|z_y(x)|^2)/(2n\beta)$
satisfies $\inf_\Omega(p_y-u)=0$. Since $\nabla p_y=-z_y/n$,
\[
 \partial_\nu p_y+\beta p_y
 =\beta U(y)/\theta+|z_y(x)-\nu|^2/(2n)\ge\beta U(y)/\theta>0.
\]
Lemma~\ref{barrier} excludes boundary limits of minimizing sequences.
Compactness and interior continuity give attainment. Uniform convergence
$p_{y_j}\to p_y$ on $\overline\Omega$ makes $(x_j)$ such a sequence.
\end{proof}

At contact, $z_y(x)=-n\nabla u(x)$ and $D^2u(x)\le(\beta/n)\Id$
by the derivative tests for $p_y-u$. Put
\begin{align*}
 T(x)&=\theta x-n(1-\theta)\nabla u(x),\\
 K&=\{x\in\Omega:U(T(x))=\theta(u(x)-b)+(1-\theta)Q(-n\nabla u(x))>0\}.
\end{align*}
Then $K$ is Borel and $T(K)=D$. On $K$, $A=DT$ is symmetric positive
semidefinite with $\tr A=n$ by $-\Delta u=1$. Thus $0\le J=\det A\le1$.
The area formula applied by interior exhaustion gives
\begin{equation}\label{volume}
 |D|\le\int_K J\,dx\le |K|\le\omega.
\end{equation}

\section{Variation of the inverse map}

Expanding \eqref{conv} exhibits a convex potential
\begin{align*}
 \Psi(y)&=\frac{|y|^2}{2\theta}+\frac n\beta U(y)\\
 &=\sup_{x\in\Omega}\left\{x\cdot y-\frac\theta2|x|^2+
 \frac{n\theta}{\beta}(u(x)-b)+\frac{1-\theta}{2\beta}\right\}.
\end{align*}
Define almost everywhere, using Borel representatives,
\[
 S(y)=\nabla\Psi(y),\qquad F(y)=S(y)-y=\beta^{-1}(y+n\nabla U(y)).
\]
Where $\Psi$ is differentiable in $D$, every maximizer is a subgradient
and hence equals $S(y)$. Thus for Borel $H\subset\R^n$,
\begin{equation}\label{mass}
 |\{y\in D:S(y)\in H\}|\le\int_{K\cap H}J\,dx\le|\Omega\cap H|.
\end{equation}
Indeed, up to a null set these $y$ belong to $T(K\cap H)$, so the
area formula applies as in \eqref{volume}.

\begin{proposition}\label{inverse}
The field $F$ has locally bounded variation on $\R^n$, and
$\mu=\Leb+\Delta U$ is a nonnegative Radon measure on $D$.
For every Borel $L\subset D$,
\begin{equation}\label{variation}
 |DF|(L)\le C(\omega-|D|)^{1/2}+\frac n\beta\mu(L),
\end{equation}
where $|DF|$ denotes total variation of the distributional derivative.
\end{proposition}

\begin{proof}
Discard the nondifferentiability points of $\Psi$ and the critical
values of $T$, null sets by Rademacher's and Sard's theorems. At
each remaining $y\in D$ the unique maximizer $x$ has $A(x)>0$.
Choose a neighborhood of $x$ on which $T$ is a diffeomorphism.
By compactness and Lemma~\ref{contact}, all maximizers near $y$ lie
in this neighborhood, hence coincide with the smooth local inverse.
Substitution in \eqref{conv} gives smoothness of $U$. The union $G$
of these neighborhoods in $D$ has full measure there, and
$DS(y)=A(S(y))^{-1}$ on $G$.

By convexity every second directional derivative of $\Psi$ is a
positive distribution, hence a measure. Polarization gives a positive
semidefinite matrix measure $D^2\Psi$. Thus $F\in BV_{\mathrm{loc}}$ and
\[
 DF=D^2\Psi-\Id\,\Leb,\qquad \tr DF=(n/\beta)\mu.
\]
On $G$, $\tr(A(S(y))^{-1})\ge n$ since $\tr A=n$. On $D\setminus G$,
$DF$ coincides with $D^2\Psi$. This proves $\mu\ge0$. Since trace
dominates Frobenius norm on positive semidefinite matrices, summing
over measurable partitions gives
$|DF|(L\setminus G)\le(n/\beta)\mu(L\setminus G)$.

For the regular part write $\ell,h$ for the extreme eigenvalues of
$A$ on $K$. Averaging these two gives a determinant at most one by
arithmetic--geometric mean. Since $\ell\le1\le h$ and $\ell+h\le n$,
\[
 \det A\le\frac{4\ell h}{(\ell+h)^2},\qquad
 |A-\Id|^2\le n(h-\ell)^2\le n^3(1-\det A).
\]
For $A>0$, diagonalization gives
$J|A^{-1}-\Id|\le n^{n-1}|A-\Id|$, since each product of $n-1$
eigenvalues is at most $n^{n-1}$. Every $y\in G$ has exactly one
preimage in $K$, with $J>0$. By the area formula and Cauchy--Schwarz,
\begin{align*}
 |DF|(G)&=\int_{K\cap T^{-1}(G)}J|A^{-1}-\Id|\,dx\\
 &\le C\int_K\sqrt{1-J}\,dx
 \le C|K|^{1/2}\left(|K|-\int_K J\,dx\right)^{1/2}.
\end{align*}
Now \eqref{volume} gives \eqref{variation}.
\end{proof}

\section{Choosing a superlevel set}

If $M\le0$, then $\delta\ge q$ by \eqref{peak}, so $\A(\Omega)\le2$
suffices. Suppose $M>0$. For $0\le t<M$ put
\[
 E_t=\{U>t\},\qquad m(t)=|E_t|,\qquad
 H(t)=q(m(t)/\omega)^{2/n}.
\]
Thus $H(t)$ is the Dirichlet torsion maximum on a ball of volume
$m(t)$. Write $P(E)=|D\one_E|(\R^n)$ for perimeter and
$I(v)=n\omega^{1/n}v^{1-1/n}$ for the isoperimetric profile.

\begin{lemma}\label{profile}
For $0\le t<M$,
\begin{equation}\label{sandwich}
 M-t\le H(t)\le H(0)-t\le q-t.
\end{equation}
Moreover,
\begin{equation}\label{loss}
 \int_0^M[P(E_t)-I(m(t))+\mu(E_t)]\,dt
 \le C(H(0)-M)\le C\theta\delta.
\end{equation}
\end{lemma}

\begin{proof}
For $t>0$ the Lipschitz test $\phi_h=\min\{1,(U-t)_+/h\}$ has compact
support in $D$. Approximating uniformly and in $H^1$ by smooth tests
supported in a fixed compact subset of $D$ gives
\[
 \frac1h\int_{\{t<U<t+h\}}|\nabla U|^2
 =\int_D\phi_h\,dy-\int_D\phi_h\,d\mu
 \longrightarrow m(t)-\mu(E_t)
\]
as $h\downarrow0$. Coarea and Cauchy--Schwarz give
\[
 \left(\frac1h\int_t^{t+h}P(E_s)\,ds\right)^2
 \le\frac{m(t)-m(t+h)}h\,\frac1h
 \int_{\{t<U<t+h\}}|\nabla U|^2.
\]
Thus $P(E_t)^2\le-m'(t)[m(t)-\mu(E_t)]$ almost everywhere by
Lebesgue differentiation and monotonicity of $m$. The bracket is
strictly positive at these levels since $P(E_t)\ge I(m(t))>0$
and $m'$ is finite almost everywhere.

As $(q(v/\omega)^{2/n})'=v/I(v)^2$, we obtain, writing $m=m(t)$,
\begin{align*}
 -H'(t)-1&\ge\frac{P(E_t)^2}{I(m)^2}\frac{m}{m-\mu(E_t)}-1\\
 &\ge2\frac{P(E_t)-I(m)}{I(m)}+\frac{\mu(E_t)}m .
\end{align*}
Here $(1+a)^2/(1-z)\ge1+2a+z$ for $a\ge0$ and $0\le z<1$.
On each interval the drop of $H$ dominates the integral of $-H'$,
even in the presence of jumps or singular continuous variation.
Applying this on either side of $t$ with $H(M-)\ge0$ and
$H(0)\le q$ by \eqref{volume} gives \eqref{sandwich}. Integration
over $(0,M)$ with $m\le\omega$ and $I(m)\le n\omega$ yields
\eqref{loss} by \eqref{peak}.
\end{proof}

In particular $\delta\ge0$. For small positive $\delta$, at levels
of order $\sqrt{\theta\delta}$,
\eqref{loss} gives a perimeter excess of this order on average.
Using quantitative isoperimetry here would lose a square root.
Instead we estimate the Dirichlet torsional rigidity of $D$.

For bounded nonempty open $L$ put
\[
 \T(L)=\sup_{0\ne w\in H^1_0(L)}
 \frac{(\int_L|w|)^2}{\int_L|\nabla w|^2}.
\]
At Lebesgue exponent one the variational eigenvalue of Brasco,
De Philippis and Velichkov is $1/\T(L)$. Their sharp Faber--Krahn
inequality \cite[Main Theorem, (1.9) in the preprint]{BDPV} gives
\begin{equation}\label{saint}
 |L|^{(n+2)/n}\left(\frac1{\T(L)}-\frac1{\T(B_{r_L})}\right)
 \ge c_n\A(L)^2
\end{equation}
without boundary regularity. On $B_r$, testing the equation for
$w_r=q(r^2-|x|^2)$ with $|w|$ and applying Cauchy--Schwarz gives
optimality of $w_r$, so $\T(B_r)=\int_{B_r}w_r=\omega r^{n+2}/[n(n+2)]$.

\begin{proposition}\label{level}
If $\theta\delta\le\eps^2$ and $0<\eps\le\eps_0(n)$, there exist
$a\in\R^n$ and $t\in(\eps,2\eps)$ such that $E=E_t$ satisfies
$\omega/2\le |E|\le\omega$ and
\begin{equation}\label{chosen}
 |E\triangle B_1(a)|+P(E)-I(|E|)+|DF|(\overline E)\le C\eps.
\end{equation}
\end{proposition}

\begin{proof}
Take $q-\eps_0^2-2\eps_0\ge q/2$. Then $M\ge q-\eps^2>2\eps$,
and \eqref{sandwich} gives $m(t)\ge\omega((M-t)/q)^{n/2}$.
In particular
\begin{equation}\label{missing}
 \omega-|D|\le C\eps^2,\qquad \omega-m(2\eps)\le C\eps.
\end{equation}
Testing $\Leb+\Delta U\ge0$ with $(U-t)_+$ for $t>0$ gives
$\int_{E_t}|\nabla U|^2\le\int_D(U-t)_+$. These compactly supported
truncations converge in $H^1(\R^n)$ to $U_+$ by dominated convergence
for functions and gradients. Thus $U_+\in H^1_0(D)$ upon restriction,
and $\int_D|\nabla U|^2\le\int_D U$. Using this competitor and the
lower bound on $m$ gives
\[
 \T(D)\ge\int_0^M m(t)\,dt\ge\T(B_1)(M/q)^{1+n/2}
 \ge\T(B_1)-C\eps^2.
\]
Since $M\ge q/2$, we have $c\le\T(D)\le\T(B_{r_D})\le\T(B_1)$
by \eqref{saint} and \eqref{volume}. Consequently
\[
 \A(D)^2\le C|D|^{(n+2)/n}
 \frac{\T(B_{r_D})-\T(D)}{\T(D)\T(B_{r_D})}\le C\eps^2.
\]
Choose $a$ with $|D\triangle B_{r_D}(a)|\le |D|(\A(D)+\eps)$.
Enlarging the ball to radius one costs $\omega-|D|$ in volume.
Hence $|D\triangle B_1(a)|\le C\eps$.

By \eqref{loss}, on at least half of $(\eps,2\eps)$ we have
$P(E_t)-I(m(t))+\mu(E_t)\le C\eps$. Choose such a $t$ with
$|DF|(\{U=t\})=0$. Only countably many disjoint levels in the compact
set $\{U\ge\eps\}\subset D$ can have positive mass. As
$\partial E_t\subset\{U=t\}$, \eqref{variation} and \eqref{missing}
give
\[
 |DF|(\overline E_t)=|DF|(E_t)
 \le C(\omega-|D|)^{1/2}+(n/\beta)\mu(E_t)\le C\eps
\]
using $\beta\ge1$. Since $|D\setminus E_t|\le\omega-m(2\eps)$,
\eqref{chosen} follows. Decrease $\eps_0$ if needed for $|E_t|\ge\omega/2$.
\end{proof}

\section{Transfer to the original domain}

\begin{lemma}\label{transfer}
Let $E$ be bounded and open with finite perimeter and
$\omega/2\le v=|E|\le\omega$. If $F$ is an $\R^n$-valued field of
locally bounded variation near $\overline E$, there exists $d\in\R^n$
such that for every $a\in\R^n$,
\begin{multline}\label{escape}
 |\{y\in E\cap B_1(a):y+F(y)\notin B_1(a+d)\}|\\
 \le C[P(E)-I(v)+|DF|(\overline E)].
\end{multline}
\end{lemma}

\begin{proof}
Put $e=P(E)-I(v)$ and $V=|DF|(\overline E)$. Choose each $d_i$ to
be a median of $F_i$ on $E$, so each strict side has measure at
most $v/2$. The lower half quantile gives such a choice.
We first show that the zero extension
\[
 g=\one_E\sum_{i=1}^n\min\{1,|F_i-d_i|\}
 \quad\text{satisfies}\quad
 \int_{\R^n}g+|Dg|(\R^n)\le C(e+V).
\]
Fix $i$ and $\sigma=\pm1$. Set
\[
 f=\min\{1,(\sigma(F_i-d_i))_+\},\quad
 h=\one_E f,\quad k=\one_E(1-f).
\]
The key is to count the boundary cost of this pair only once. We claim
\begin{equation}\label{pair}
 |Dh|(\R^n)+|Dk|(\R^n)\le P(E)+2V.
\end{equation}
Apply the same truncation to $F*\eta_\rho$ to obtain $f_\rho$,
where $\eta_\rho$ is a smooth nonnegative mollifier of mass one
supported in $B_\rho$. For small $\rho$, $f_\rho$ is Lipschitz near
$\overline E$ and takes values in $[0,1]$. By the unit Lipschitz
bound of the truncation and Fubini,
\[
 \int_E|\nabla f_\rho|\le\int_E(\eta_\rho*|DF|)(y)\,dy
 \le |DF|(\{y:\dist(y,E)<\rho\}).
\]
The product rule gives
\begin{align*}
 &|D(\one_E f_\rho)|(\R^n)+|D(\one_E(1-f_\rho))|(\R^n)\\
 &\qquad\le\int(f_\rho+1-f_\rho)\,d|D\one_E|
       +2\int_E|\nabla f_\rho|.
\end{align*}
One may justify the rule by approximating the multiplier smoothly,
uniformly and in $W^{1,1}$ near $\overline E$. Both products converge
in $L^1$ to $h,k$ respectively. The neighborhoods decrease to
$\overline E$ and have finite variation measure for small $\rho$.
Lower semicontinuity now proves \eqref{pair}.

Write $\lambda=I(v)/v$. For $0<s<1$, the superlevel sets of $h,k$
have volumes at most $v/2,v$ respectively. Since
$I(w)/w=n\omega^{1/n}w^{-1/n}$, coarea and isoperimetry give
\[
 |Dh|(\R^n)\ge2^{1/n}\lambda\int h,\qquad
 |Dk|(\R^n)\ge\lambda\int k=I(v)-\lambda\int h.
\]
Adding and using \eqref{pair} yields
$(2^{1/n}-1)\lambda\int h\le e+2V$. Using the bound for $|Dk|$
again gives $|Dh|(\R^n)\le e+2V+\lambda\int h$. Since $\lambda\ge n$,
summing over signs and indices proves the bound for $g$.
This argument uses a single median per coordinate over all of $E$,
regardless of the number of components.

For any compactly supported nonnegative $g\in BV(\R^n)$ we claim
\begin{equation}\label{sphere}
 |\{y\in B_1(a):g(y)\ge1-|y-a|\}|
 \le C\left(\int g+|Dg|(\R^n)\right).
\end{equation}
First take $g$ smooth, $r=|y-a|$, $w=\min\{g,(1-r)_+\}$ and
$L=\{y\in B_1(a):g(y)>1-r\}$. Integrating the divergence of
$(y-a)w$ gives
\[
 \int_L r=n\int w+\int_{B_1(a)\setminus L}(y-a)\cdot\nabla g
 \le n\int g+\int|\nabla g|.
\]
Indeed $w$ is compactly supported and Lipschitz, and the gradients
of its branches agree almost everywhere on their coincidence set.
On $L$ either $r\ge1/2$ or $g>1/2$, giving the bound for $|L|$.
For general $g$, mollifications of $2g$ converge almost everywhere
to $2g$ and have gradient integrals at most $2|Dg|(\R^n)$. Where
$g\ge1-r>0$ they eventually exceed $1-r$ at points of convergence.
Fatou's lemma yields \eqref{sphere} with the nonstrict inequality.

Every point counted in \eqref{escape} satisfies $|F(y)-d|\ge1-|y-a|$.
Since our zero extension dominates $\min\{1,|F-d|\}$ in $E$,
\eqref{sphere} proves the assertion.
\end{proof}

\begin{proof}[Proof of \eqref{bound}]
For $\theta\delta\le\eps^2$ and $0<\eps\le\eps_0$, take $E,a$ from
Proposition~\ref{level}. Apply Lemma~\ref{transfer} with $F=S-\Id$.
By \eqref{mass}, \eqref{escape} and \eqref{chosen},
\begin{align*}
 |\Omega\cap B_1(a+d)|
 &\ge|\{y\in E\cap B_1(a):S(y)\in B_1(a+d)\}|\\
 &\ge |E\cap B_1(a)|-C\eps\ge\omega-C\eps .
\end{align*}
Equal volumes give $\omega\A(\Omega)\le
2(\omega-|\Omega\cap B_1(a+d)|)\le C\eps$. Take
$\eps=\sqrt{\theta\delta}\le\sqrt\delta$ if
$0<\theta\delta\le\eps_0^2$, and let $\eps\downarrow0$ if $\delta=0$.
Otherwise $\delta>\eps_0^2$ and $\A(\Omega)\le2$ suffices.
\end{proof}

\section{Sharpness on ellipsoids}

\begin{proof}[Proof of the sharpness assertion in Theorem~\ref{main}]
Let $L_s=\diag(e^s,e^{-s},1,\ldots,1)$, $\Omega_s=L_sB_1$ and
$|s|\le1/4$. Since $\det L_s=1$, $|\Omega_s|=\omega$.
The inclusions $B_{e^{-|s|}}\subset\Omega_s\subset B_{e^{|s|}}$
give $|\Omega_s\triangle B_1|\le C|s|$. The harmonic polynomial
$p(x)=x_1^2-x_2^2$ detects the deformation, since
\[
 \int_{\Omega_s}p-\int_{B_1}p=\frac{\omega}{n+2}(e^{2s}-e^{-2s}).
\]
As $|p|\le e^{2|s|}$ on the union, $|\Omega_s\triangle B_1|\ge c|s|$.

The symmetric difference of two unit balls increases monotonically
with the distance between centers. Slicing parallel to the displacement
reduces this to intervals of equal length $\ell$ whose centers are
distance $d$ apart, with symmetric difference of length $2\min(\ell,d)$.
Hence by central symmetry of $\Omega_s$,
\[
 |B_1(a)\triangle B_1|\le |B_1(a)\triangle B_1(-a)|
 \le 2|\Omega_s\triangle B_1(a)|.
\]
Thus $|\Omega_s\triangle B_1|\le3|\Omega_s\triangle B_1(a)|$ for
every $a$, proving $\A(\Omega_s)\asymp_n|s|$.

To cancel the first variation of the Robin data, set
\[
 V_s=b+Q+s c_\beta p,\qquad c_\beta=\frac{1+\beta}{n(2+\beta)}.
\]
Then $-\Delta V_s=1$. At $x=L_s\xi$, $|\xi|=1$, the outer normal is
$\nu=L_s^{-1}\xi/|L_s^{-1}\xi|$. Taylor expansion of $e^{\pm2s}$
and $|L_s^{-1}\xi|\ge e^{-|s|}$ give uniformly in $\xi$
\begin{align*}
 |x|^2&=1+2s p(\xi)+O(s^2),& p(x)&=p(\xi)+O(|s|),\\
 x\cdot\nu&=1+s p(\xi)+O(s^2),&
 \partial_\nu p(x)&=2p(\xi)+O(|s|).
\end{align*}
Indeed $x\cdot\nu=|L_s^{-1}\xi|^{-1}$ and
$\partial_\nu p(x)=2p(\xi)x\cdot\nu$. As $\beta b=1/n$ and
$0<c_\beta\le1/n$,
\[
 \partial_\nu V_s+\beta V_s
 =s p(\xi)\left[-\frac{1+\beta}{n}+(2+\beta)c_\beta\right]
 +O_n((1+\beta)s^2).
\]
The bracket vanishes and $1+\beta\le2\beta$. Subtracting $Cs^2$
from $V_s$ decreases the boundary residual by $C\beta s^2$, making
it nonpositive for a dimensional $C$. Testing the difference with
$(V_s-Cs^2-u_{\Omega_s,\beta})_+$ gives $u_{\Omega_s,\beta}\ge V_s-Cs^2$
in $\Omega_s$. In particular,
\[
 \|u_{\Omega_s,\beta}\|_\infty\ge u_{\Omega_s,\beta}(0)
 \ge V_s(0)-Cs^2=b+q-Cs^2 .
\]
Together with \eqref{bound} this proves
$cs^2\le\delta(\Omega_s,\beta)\le Cs^2$. For every $\alpha<2$,
$\delta(\Omega_s,\beta)/\A(\Omega_s)^\alpha$ tends uniformly to zero
as $s\to0$ through nonzero values.
\end{proof}

\section*{Acknowledgments} The author takes responsibility for the results,
references, and exposition.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}